\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\D}{\mathsf{D}}
\title{The Erd\H{o}s--Burgess constant of $\Z/n\Z$\\ for $n=120$, $168$ and $180$}
\author{Robert Foster}
\date{January 2027}
\begin{document}
\maketitle

\begin{abstract}
The Erd\H{o}s--Burgess constant $I(n)$ of the multiplicative semigroup of $\Z/n\Z$ is the least $\ell$ such that every sequence of $\ell$ residues modulo $n$ has a nonempty subsequence whose product is idempotent. Hao, Wang and Zhang proved $I(n)\ge \D((\Z/n\Z)^\times)+\Omega(n)-\omega(n)$, where $\D$ is the Davenport constant, and conjectured equality. The conjecture is known for prime powers, squarefree $n$, $n$ with two prime factors, twice such odd $n$, and further families; by our count, the smallest values of $n$ left open are $120$, $168$ and $180$. We compute $I(120)=9$, $I(168)=11$ and $I(180)=16$, so the conjecture holds in these three cases. The computation is an exact search over sets of subsequence products, after a simple reduction: at each prime power $p^k$ dividing $n$ it is enough to consider units and elements of $p$-adic valuation $1$. Each value was found by at least two separately written programs.
\end{abstract}

\section{Introduction}

Let $S$ be a finite commutative semigroup, written multiplicatively. Its Erd\H{o}s--Burgess constant $I(S)$ is the least $\ell$ such that every sequence of $\ell$ elements of $S$ (repetitions allowed) has a nonempty subsequence whose product $e$ is idempotent, $e^2=e$. The question goes back to Erd\H{o}s and Burgess~\cite{Burgess}. For a finite abelian group it is the Davenport constant $\D(G)$, the least $\ell$ such that every sequence of $\ell$ elements has a nonempty subsequence with product $1$.

Write $I(n)$ for the constant of the multiplicative semigroup of $\Z/n\Z$, $U(n)=(\Z/n\Z)^\times$ for its unit group, and $\Omega(n)$ and $\omega(n)$ for the number of prime factors of $n$ with and without multiplicity. Hao, Wang and Zhang~\cite{HWZ} proved
\begin{equation}\label{eq:lower}
I(n)\ \ge\ \D(U(n))+\Omega(n)-\omega(n)
\end{equation}
for every $n>1$, with equality when $n$ is a prime power or squarefree, and conjectured equality for all $n>1$~\cite[Conjecture~3.2]{HWZ}. Kravitz and Sah~\cite{KS} proved the conjecture when $n$ has exactly two distinct prime factors, and for $2m$ whenever it holds for an odd $m$. A recent note~\cite{OAMD} bounds $I(n)$ by the Davenport constant of a larger group and proves the conjecture for further values such as $n=60$, $240$, $340$ and $12q$ for primes $q\ge5$; it states that the first value left open is $n=120$. By our count of the cases covered by these results, the open values below $400$ are
\[
120,\ 168,\ 180,\ 252,\ 260,\ 264,\ 280,\ 300,\ 312,\ 315,\ 336,\ 360,\ 364,\ 396 .
\]

\begin{theorem}\label{thm:main}
$I(120)=9$, $I(168)=11$ and $I(180)=16$.
\end{theorem}

\begin{corollary}\label{cor}
The conjecture of Hao, Wang and Zhang holds for $n=120$, $168$ and $180$.
\end{corollary}

\begin{proof}
Write $U(n)\cong C_{n_1}\oplus\dots\oplus C_{n_r}$ with $n_1\mid\dots\mid n_r$ and $\D^*=1+\sum(n_i-1)$. Always $\D\ge\D^*$. Here
\[
U(120)\cong C_2^3\oplus C_4,\qquad U(168)\cong C_2^3\oplus C_6,\qquad U(180)\cong C_2^2\oplus C_{12},
\]
with $\D^*=7$, $9$ and $14$, and $\Omega(n)-\omega(n)=2$ in all three cases. By~\eqref{eq:lower} and Theorem~\ref{thm:main}, $\D(U(n))+2\le I(n)=\D^*+2\le \D(U(n))+2$, so equality holds throughout.
\end{proof}

As a by-product, $\D=\D^*$ for these three groups; for $C_2^3\oplus C_4$ this is Olson's theorem for $p$-groups~\cite{Olson}.

The lower bounds in Theorem~\ref{thm:main} are~\eqref{eq:lower}, and explicit examples are given in Section~\ref{sec:comp}. The upper bounds are computed. A direct search over sequences modulo $n$ did not finish for $n=168$ and $180$ in several runs of three to six hours; two observations make the search small enough.

\section{A reduction to valuation one}\label{sec:red}

Let $n=\prod_{i=1}^{s}p_i^{k_i}$. By the Chinese remainder theorem a residue $x$ is a tuple $(x_1,\dots,x_s)$ with $x_i\in\Z/p_i^{k_i}\Z$, and products are taken componentwise. The idempotents of $\Z/p^k\Z$ are $0$ and $1$, so $x$ is idempotent if and only if every $x_i$ is $0$ or $1$.

For $x_i\in \Z/p_i^{k_i}\Z$ let $v_i(x)\in\{0,\dots,k_i\}$ be its $p_i$-adic valuation, with $v_i(0)=k_i$. The $i$-th component of a product of $x^{(1)},\dots,x^{(m)}$ is idempotent exactly when
\begin{itemize}
\item all $v_i(x^{(j)})=0$ and the product of the units $x_i^{(j)}$ is $1$, or
\item $\sum_j v_i(x^{(j)})\ge k_i$, so that the component is $0$.
\end{itemize}
Indeed, if some but not enough valuations are positive, the component is a nonzero non-unit.

\begin{lemma}\label{lem:red}
Let $x$ be a sequence modulo $n$ with no nonempty idempotent subproduct. Replace one term $y$, and one index $i$ with $v_i(y)\ge2$, by a residue $y'$ that agrees with $y$ in every other component and has $v_i(y')=1$. The new sequence again has no nonempty idempotent subproduct.
\end{lemma}

\begin{proof}
A subproduct of the new sequence that does not use $y'$ is a subproduct of the old one. A subproduct that uses $y'$ has the same components as the corresponding old one except the $i$-th. Its $i$-th component is not a unit, because $v_i(y')\ge1$. So it is idempotent only if its valuations add up to at least $k_i$, and then the old valuations, which are at least as large, do too. So the old subproduct would be idempotent as well.
\end{proof}

Applying the lemma repeatedly, a longest sequence without idempotent subproducts may be taken with every component a unit or of valuation exactly $1$. For such sequences only the following data matter: for each $i$, either the unit $x_i\in U(p_i^{k_i})$, or the symbol $\nu$ for valuation $1$. A product is then described, at each $i$, by a unit or by the number $c\in\{1,\dots,k_i\}$ of factors $\nu$ (capped at $k_i$), and it is idempotent at $i$ exactly when it is the unit $1$ or $c=k_i$. We call this finite commutative monoid $M(n)$ the \emph{reduced model}. It has $\prod_i(|U(p_i^{k_i})|+k_i)$ elements, of which $\prod_i(|U(p_i^{k_i})|+1)$ occur as single terms. For $n=168$ these numbers are $147$ and $105$; for $n=180$ they are $160$ and $105$.

\section{Search over sets of products}\label{sec:alg}

For a sequence $x$ in $M(n)$ let $P(x)$ be the set of its nonempty subproducts. A term $y$ can be appended without creating an idempotent subproduct if and only if neither $y$ nor any $y\,m$ with $m\in P(x)$ is idempotent, and then
\[
P(x,y)=P(x)\cup\{y\}\cup yP(x).
\]
Both depend only on $P(x)$. So the length $L(P)$ of the longest continuation from a set $P$ satisfies
\[
L(P)=\max_{y\ \text{allowed}}\bigl(1+L(P\cup\{y\}\cup yP)\bigr),
\]
and $I(n)=L(\emptyset)+1$. The recursion ends: the new set is strictly larger than $P$, since otherwise $y\in P$ and $yP\subseteq P$, so all powers of $y$ lie in $P$, among them an idempotent. We store $L(P)$ in a table, with $P$ as a bit set.

\paragraph{Symmetry.} For each $i$, every automorphism of the group $U(p_i^{k_i})$, applied to the unit components and fixing $\nu$ and the counts, is an automorphism of $M(n)$ that maps idempotents to idempotents. Such maps preserve $L$, so the table stores each $P$ under the least of its images. We use the power maps $u\mapsto u^a$ that are bijective and, for $U(8)\cong C_2^2$, all six automorphisms; the program checks that each map respects multiplication and idempotents before using it. This gives $12$ maps for $n=168$ and $4$ for $n=180$.

\paragraph{Memory.} The table is allocated once, in buckets of four entries. When a bucket is full one entry is overwritten. A lost entry is only recomputed when it is needed again, so the result stays exact.

\section{Computations}\label{sec:comp}

All runs of the main program used one processor core of an NVIDIA DGX Spark and a table of $40$ GB.
\begin{center}
\begin{tabular}{rrrrrr}
$n$ & $I(n)$ & elements of $M(n)$ & stored sets & overwritten & time\\\hline
$120$ & $9$ & $105$ & $419\,566$ & $0$ & $<10$ s\\
$168$ & $11$ & $147$ & $29\,183\,643$ & $81$ & $8$ min\\
$180$ & $16$ & $160$ & $271\,009\,113$ & $1\,983\,050$ & $40$ min
\end{tabular}
\end{center}
Without symmetry, $n=168$ needed $295\,240\,017$ stored sets and $23$ minutes, with the same value.

\paragraph{Checks.} The program agrees with a separate exhaustive search over multisets of residues for all $2\le n\le60$ and for $n=120$, where that search took $13$ minutes. A second program, written separately from a description of the two ideas above, gives the same values for $2\le n\le 60$, $n=120$ and $n=168$; its run for $n=180$ did not fit in the memory of its machine. A third program, also written separately from the same description, gives the same values for $2\le n\le 60$ and for $n=120$, $168$ and $180$. It uses fewer symmetries (none of $U(8)$ beyond power maps), so it stored $159$ million sets for $n=168$ and $278$ million for $n=180$, and took $54$ minutes and $1$ hour $52$ minutes. Its example sequences also pass the direct check described below.

\paragraph{Examples.} The following sequences have no nonempty idempotent subproduct, which we checked directly over all subsequences:
\begin{align*}
n=120:&\quad 2,2,2,3,3,11,21,41;\\
n=168:&\quad 2,68,13,44,128,55,22,139,152,106;\\
n=180:&\quad 128,128,128,128,128,128,157,159,91,46,38,59,83,83,83.
\end{align*}
Their lengths are $8$, $10$ and $15$, so $I(n)$ exceeds each length, as~\eqref{eq:lower} also gives.

\paragraph{Larger cases.} For $n=252$ and $n=264$ the search did not finish within two hours and $34$ GB of memory. A heuristic search for long sequences in all $72$ open values $120<n<1000$ found, for $70$ of them, a sequence of length $\D^*(U(n))+\Omega(n)-\omega(n)-1$, and for none a longer one; this is only weak evidence, since it finds lower bounds.

\section{Use of AI systems}

AI systems did most of the technical work, and we say this plainly. Claude (Anthropic), working as Claude Code, chose the question, found the reduction of Section~\ref{sec:red} and the search of Section~\ref{sec:alg}, wrote the main program and checked all results, and drafted this text. Bugsy, a local agent (Hermes Agent with the model Qwen4-35B-A3B), wrote the second program from a description of the method, and found the example for $n=180$ and the long sequences for the larger cases. Clyde, another local agent (OpenClaw with Qwen4-35B-A3B), wrote the third program from the same description and confirmed the value for $n=180$. Bonnie and Floyd, two more local agents (Hermes Agent with Qwen models), wrote earlier direct searches; Bonnie's found the example for $n=168$. The author directed the work, takes full responsibility for the content, and is not a professional mathematician. No mathematician has reviewed the work so far.

\end{document}